\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Gluing Nygaard-filtered prismatizations over Z[1/N]: finite etale covers and partial Frobenius spans},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Arithmetic geometry and prismatic cohomology. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\G}{\mathbf G}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}

\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\fm}{\mathfrak m}

\newcommand{\et}{\mathrm{\acute et}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spf}{Spf}
\DeclareMathOperator{\FEt}{FEt}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\rk}{rk}
\newcommand{\Syn}{\mathrm{Syn}}

\newcommand{\BK}{\mathrm{BK}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\dist}{\mathrm{dist}}
\newcommand{\infp}{\mathrm{inf}}
\DeclareMathOperator{\Fin}{Fin}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Vect}{Vect}
\DeclareMathOperator{\WCart}{WCart}
\DeclareMathOperator{\Rees}{Rees}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\dR}{dR}
\DeclareMathOperator{\HT}{HT}
\DeclareMathOperator{\Hod}{Hod}

\title[{Gluing Nygaard-filtered prismatizations over $\Z[1/N]$}]{Gluing Nygaard-filtered prismatizations over $\Z[1/N]$:\\
finite \'etale covers and partial Frobenius spans}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{December 2026 (version 3)}
\begin{document}
\begin{abstract}
For an integer $N\ge 2$ we glue the Nygaard-filtered prismatizations
$\WCart_p^{\cN}=(\Spf\Z_p)^{\cN}$, for all primes $p\nmid N$, to the global
Rees stack $\cH=(\A^1/\G_m)_{\Z[1/N]}$ along the de Rham maps
$i_{\dR,p}\colon(\A^1/\G_m)_{\Spf\Z_p}\to\WCart_p^{\cN}$, obtaining a stack
$\cX_N^{\cN}$. The de Rham and Hodge--Tate opens $j_{\dR,p},j_{\HT,p}$ are
kept apart, so Frobenius enters as a correspondence rather than through the
syntomification. We prove unconditionally for every prime $p$ that pullback
along the Rees map $\WCart_p^{\cN}\to(\A^1/\G_m)_{\Spf\Z_p}$ is an
equivalence on finite \'etale covers, via an explicit fpqc
$\G_m^\sharp$-gerbe presentation $\cP/H\to\WCart_p^{\cN}$, and likewise
$\FEt(\WCart_p)\simeq\FEt(\WCart_p^{\cN,(2)})\simeq\Fin(\Gal(\overline{\F}_p/\F_p))$.
Combining this with $\FEt(\cH)\simeq\Fin(\Pi_N)$ gives unconditionally
$\FEt(\cX_N^{\cN})\simeq\Fin(\Pi_N)$, where
$\Pi_N=\pi_1^{\et}(\Spec\Z[1/N])$. We also record the commuting partial
Frobenius spans on the shared-prime product
$\WCart_p^{\cN,(2)}=\WCart_p^{\cN}\times_{\Spf\Z_p}\WCart_p^{\cN}$, and
describe one-leg global shtukas on $\cX_N^{\cN}$ as compatible families of
vector-bundle gauges with Frobenius and a Hodge-filtered bundle on $\cH$.
Using the Breuil--Kisin Rees chart of $\WCart_p^{\cN}$ and Bhatt's
criterion for locally free cohomology of perfect complexes, we prove that
for any smooth proper $\Z_p$-scheme with $p$-torsion-free Hodge cohomology
and degenerating mod-$p$ Hodge-to-de Rham spectral sequence---in particular
for every abelian scheme $A/\Z_p$---the cohomology sheaves
$\cH^i_{\Syn}(A)$ are vector bundles on $(\Spf\Z_p)^{\Syn}$ with
$T_{\dR}(\cH^i_{\Syn}(A))\simeq\Rees(H^i_{\dR}(A/\Z_p),\Fil^\bullet_{\Hod})$.
Thus every abelian scheme over $\Z[1/N]$ yields an unconditional one-leg
global shtuka on $\cX_N^{\cN}$. Version~3 resolves both local assumptions
left open in version~2 (Question~1.3 and Hypothesis~5.3); the global
two-leg stack and the $A_2=A_1^\vee$ irreducibility claim withdrawn in
version~2 remain outside this paper.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

\subsection*{What this paper does}

A global base for absolute shtukas over $\Z[1/N]$ should see every prime
$p\nmid N$ through a $p$-adic object that carries Frobenius, while its
finite \'etale covers stay those of $\Spec\Z[1/N]$. Gluing the de Rham and
Hodge--Tate opens of the Nygaard-filtered prismatization (which produces the
syntomification $(\Spf\Z_p)^{\Syn}$ of \cite[Def.~6.1.1]{Bha22}) can create new
loops, so here we keep the two opens apart and remember Frobenius only as a
correspondence. The base is the stack
\[
  \cX_N^{\cN}\;=\;\cH\;\amalg_{\coprod_p\cH_p}\;\coprod_{p\nmid N}\WCart_p^{\cN},
\]
glued along the de Rham maps $i_{\dR,p}$. We compute the finite \'etale
covers of $\WCart_p$, $\WCart_p^{\cN}$, $\WCart_p^{\cN,(2)}$, and
$\cX_N^{\cN}$ unconditionally, record the commuting partial Frobenius spans
on $\WCart_p^{\cN,(2)}$, and construct unconditional one-leg global shtukas
from abelian schemes over $\Z[1/N]$.

\subsection*{Changes in version 3}

Version~2 (2612.06245v2) withdrew the incorrect proofs of version~1 and left
two local statements open: whether
$t_p^*\colon\FEt(\cH_p)\to\FEt(\WCart_p^{\cN})$ is an equivalence
(v2 Question~1.3), and whether the first cohomology $F$-gauge
$\cH^1_{\Syn}(A)$ of an abelian scheme $A/\Z_p$ is a rank-$2g$ vector
bundle with de Rham realization $\Rees(H^1_{\dR}(A/\Z_p),\Fil^\bullet_{\Hod})$
(v2 Hypothesis~5.3). Version~3 proves both unconditionally:
\begin{enumerate}
\item \emph{Local finite \'etale covers and $\FEt(\cX_N^{\cN})\simeq\Fin(\Pi_N)$.}
  Section~\ref{sec:local-fet} constructs an explicit fpqc
  $\G_m^\sharp$-gerbe presentation $\cP/H\to\WCart_p^{\cN}$ directly from
  Bhatt's description of admissible $W$-modules, proves that both
  $\G_m^\sharp$-gerbes and nilideal affine group schemes are
  $\FEt$-equivalences, and deduces
  $t_p^*\colon\FEt(\cH_p)\xrightarrow{\sim}\FEt(\WCart_p^{\cN})$ for every
  prime $p$ (Theorem~\ref{thm:local-fet}). Theorem~\ref{thm:one-leg}(3)
  therefore becomes unconditional, and the same argument computes
  $\FEt(\WCart_p^{\cN,(2)})$ (Corollary~\ref{cor:two-leg-fet}).
\item \emph{Abelian-scheme $F$-gauges.}
  Section~\ref{sec:shtukas} proves Theorem~\ref{thm:smooth-proper-gauge}
  and Corollary~\ref{cor:abelian-gauge}, establishing v2 Hypothesis~5.3
  unconditionally for every abelian scheme $A/\Z_p$ (and more generally
  every smooth proper $\Z_p$-scheme with $p$-torsion-free Hodge cohomology
  and degenerating mod-$p$ Hodge-to-de Rham spectral sequence). Thus
  Example~\ref{ex:abelian} produces unconditional one-leg global shtukas
  $\cH^1(A)$ on $\cX_N^{\cN}$.
\end{enumerate}
The global two-leg stack and the v1 $A_2=A_1^\vee$ irreducibility claim
withdrawn in version~2 remain withdrawn from this paper.

\subsection*{Summary of version 2 withdrawals}

For the record, version~2 withdrew three claims of version~1 (2612.06245v1):
(i) the v1 proof of $\FEt(\cX_N^{\cN})\simeq\Fin(\Pi_N)$ used an incorrect
description of the reduced mod-$p$ locus of $\WCart_p^{\cN}$ (replaced here
by Section~\ref{sec:local-fet});
(ii) the v1 global two-leg stack used undefined products $\cH\boxtimes\cH$
and $\WCart_p^{\cN}\boxtimes\WCart_q^{\cN}$ (Remark~\ref{rem:collapse});
(iii) the v1 claim about $A_2=A_1^\vee$ had wrong Hodge--Tate weights and
an unsupported irreducibility assertion (Remark~\ref{rem:v1-motivic}).
The citations follow Bhatt's notes \cite{Bha22}, building on Drinfeld
\cite{Dri24} and Bhatt--Lurie \cite{BL22a,BL22b}.

\subsection*{Conventions}

Fix $N\ge 2$ and write $\Pi_N=\pi_1^{\et}(\Spec\Z[1/N])$. A \emph{stack}
means a stack of groupoids for the fpqc topology on the opposite of the
category of commutative rings. A functor defined only on $p$-nilpotent rings,
such as $\Spf\Z_p$ or $\WCart_p^{\cN}$, is extended by the empty groupoid
to rings in which $p$ is not nilpotent. Let $\mathbf{FEt}$ be the stack
$R\mapsto\{\text{finite \'etale $R$-algebras}\}^{\simeq}$ and $\mathbf{Vect}_r$
the stack of rank-$r$ vector bundles. For a stack $X$ we set
\[
  \FEt(X):=\Map(X,\mathbf{FEt}),\qquad \Vect_r(X):=\Map(X,\mathbf{Vect}_r).
\]
For algebraic stacks these are the usual groupoids, by descent. For finite
\'etale covers we work with groupoids. The same arguments apply to
morphisms of covers via the stack of arrows of finite \'etale algebras, and
we use this without further comment. For a profinite group $\Gamma$, $\Fin(\Gamma)$
is the category of finite continuous $\Gamma$-sets. We write
$\WCart_p:=(\Spf\Z_p)^{\triangle}$ and $\WCart_p^{\cN}:=(\Spf\Z_p)^{\cN}$ for
the prismatization and the filtered prismatization of $\Spf\Z_p$
\cite[Def.~5.3.10]{Bha22}, and
\[
  \cH:=(\A^1/\G_m)_{\Z[1/N]},\qquad \cH_p:=(\A^1/\G_m)_{\Spf\Z_p}\quad(p\nmid N).
\]
Since $p\nmid N$, every $p$-nilpotent ring is a $\Z[1/N]$-algebra, which
gives a map $\cH_p\to\cH$.

\subsection*{The local input}

We use the following structure on $\WCart_p^{\cN}$, all from \cite{Bha22}:
\begin{enumerate}
\item the Rees map $t_p\colon\WCart_p^{\cN}\to\cH_p$ \cite[Def.~5.3.10(4)]{Bha22};
\item the de Rham map. Construction~5.3.13 of \cite{Bha22} gives natural maps
  $\cH_p=\Spf\Z_p\times\A^1/\G_m\xrightarrow{c}(\Spf\Z_p)^{\dR,+}\to\A^1/\G_m$
  whose composite is the projection, and a map
  $(\Spf\Z_p)^{\dR,+}\to\WCart_p^{\cN}$ over $\A^1/\G_m$. As in
  \cite[Rem.~5.3.14]{Bha22}, we let $i_{\dR,p}\colon\cH_p\to\WCart_p^{\cN}$
  be the composite. Then
  \begin{equation}\label{eq:retract}
    t_p\circ i_{\dR,p}\;\simeq\;\id_{\cH_p};
  \end{equation}
\item two open immersions with disjoint images
  $j_{\dR,p},j_{\HT,p}\colon\WCart_p\to\WCart_p^{\cN}$ \cite[Def.~5.3.10(5)]{Bha22},
  whose coequalizer is the syntomification
  $(\Spf\Z_p)^{\Syn}$ \cite[Def.~6.1.1]{Bha22}.
\end{enumerate}

\subsection*{Main results}

\begin{definition}[The one-leg stack]\label{def:one-leg}
Let $\cX_N^{\cN}$ be the $2$-colimit, in the $(2,1)$-category of presheaves
of groupoids on rings, of the diagram
\[
  \cH\;\longleftarrow\;\coprod_{p\nmid N}\cH_p
  \;\xrightarrow{\;\coprod_p i_{\dR,p}\;}\;\coprod_{p\nmid N}\WCart_p^{\cN}.
\]
We do not stackify, which avoids set-theoretic issues with the fpqc
topology. Maps from $\cX_N^{\cN}$ into a stack such as $\mathbf{FEt}$ or
$\mathbf{Vect}_r$ are defined as maps of presheaves, and only this
universal property is used below. The definitions of $\FEt(X)$ and
$\Vect_r(X)$ above apply verbatim to presheaves of groupoids $X$.
\end{definition}

\begin{theorem}\label{thm:one-leg}
\leavevmode
\begin{enumerate}
\item Pullback along $\cH\to\Spec\Z[1/N]$ and along $\cH_p\to\Spf\Z_p$ gives
  equivalences
  \[
    \FEt(\cH)\simeq\Fin(\Pi_N),\qquad
    \FEt(\cH_p)\simeq\Fin\bigl(\Gal(\overline{\F}_p/\F_p)\bigr).
  \]
\item For every prime $p$, pullback along the Rees map
  $t_p\colon\WCart_p^{\cN}\to\cH_p$ is an equivalence
  \[
    t_p^*\colon\FEt(\cH_p)\xrightarrow{\;\sim\;}\FEt(\WCart_p^{\cN}),
  \]
  and likewise $\FEt(\WCart_p)\simeq\Fin(\Gal(\overline{\F}_p/\F_p))$
  (Proposition~\ref{prop:wcart-fet} and Theorem~\ref{thm:local-fet}).
\item The restriction functor $\rho\colon\FEt(\cX_N^{\cN})\to\FEt(\cH)$ is
  an equivalence, with quasi-inverse $\sigma$ given by pullback along the
  Rees maps $t_p$. In particular, unconditionally for every $N\ge 2$,
  \[
    \FEt(\cX_N^{\cN})\;\simeq\;\Fin(\Pi_N).
  \]
\end{enumerate}
\end{theorem}

The shared-prime product, its finite \'etale covers, and the formal gluing
and abelian-scheme examples of one-leg global shtukas are treated in
\S\ref{sec:two-leg} and \S\ref{sec:shtukas}
(Propositions~\ref{prop:spans} and~\ref{prop:shtukas},
Corollaries~\ref{cor:two-leg-fet} and~\ref{cor:abelian-gauge}, and
Theorem~\ref{thm:smooth-proper-gauge}).

\section{Finite \'etale covers of the Rees stack}\label{sec:rees}

\begin{lemma}\label{lem:graded-fet}
Let $R$ be a ring and $C$ a finite \'etale $R$-algebra with a $\Z$-grading
$C=\bigoplus_n C_n$ by $R$-submodules compatible with multiplication. Then
$C=C_0$.
\end{lemma}

\begin{proof}
Each $C_n$ is a direct summand of the finite projective $R$-module $C$, so
it suffices to show $C_n\otimes_R k=0$ for $n\ne0$ and every map $R\to k$ to
an algebraically closed field, since a finite projective module with zero
fibres is zero. Replacing $R$ by $k$, we have $C\cong k^m$ as a $k$-algebra.
Write $1=\sum_n 1_n$. Comparing homogeneous components in $c=c\cdot1$ for
homogeneous $c$ shows $c=c\cdot1_0$, so $1_0=1$ and $1\in C_0$. Hence the
grading is the coaction $\gamma\colon C\to C[u,u^{-1}]$,
$c\mapsto\sum_n c_n u^n$, which is a unital $k$-algebra map. For an idempotent $e\in C$,
$\gamma(e)$ is an idempotent of $C[u^{\pm1}]\cong k[u^{\pm1}]^m$. Since
$k[u^{\pm1}]$ is a domain, every idempotent of $k[u^{\pm1}]^m$ lies in $k^m$,
that is, in degree $0$. So $e=e_0$. The idempotents span $C$, hence $C=C_0$.
\end{proof}

\begin{lemma}\label{lem:rees-fet}
Let $R$ be a ring. Pullback along $(\A^1/\G_m)_R\to\Spec R$ is an
equivalence $\FEt(\Spec R)\xrightarrow{\sim}\FEt\bigl((\A^1/\G_m)_R\bigr)$.
\end{lemma}

\begin{proof}
Since $\A^1_R\to(\A^1/\G_m)_R$ is an fpqc cover and finite \'etale algebras
satisfy fpqc descent, $\FEt((\A^1/\G_m)_R)$ is the groupoid of
$\G_m$-equivariant finite \'etale $R[t]$-algebras. These are the $\Z$-graded
$R[t]$-algebras $B$, finite \'etale over $R[t]$, where $t$ is homogeneous of
degree $\pm1$ according to the convention for the action. After possibly
replacing the grading by its negative, we may assume $\deg t=1$. Pullback
sends $C$ to $C[t]$ with $C$ in degree $0$.

\emph{Essential surjectivity.} Let $B$ be such an algebra. It is generated as
an $R[t]$-module by finitely many homogeneous elements, so $B_n=0$ for
$n\ll0$. The quotient $B/tB$ is a graded finite \'etale $R$-algebra, so
$B/tB=(B/tB)_0$ by Lemma~\ref{lem:graded-fet}. In particular
$B_0\to B/tB$ is surjective. Let $M:=B/R[t]B_0$. This is a finitely
generated graded $R[t]$-module, bounded below, with $M/tM=0$. If $M\ne0$,
let $n$ be the least degree with $M_n\ne0$. Then $M_n=tM_{n-1}=0$, a
contradiction, so $M=0$. Hence $B_n=t^nB_0$ for $n\ge0$ and $B_n=0$ for
$n<0$. As $B$ is flat over $R[t]$, multiplication by $t$ is injective on
$B$, so $B_0[t]=B_0\otimes_RR[t]\to B$ is an isomorphism. Finally
$B_0\cong B/tB$ is finite \'etale over $R$.

\emph{Full faithfulness.} A graded $R[t]$-algebra map $C[t]\to C'[t]$ sends
degree $0$ to degree $0$, so it is $f[t]$ for a unique $R$-algebra map
$f\colon C\to C'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one-leg}(1)]
Lemma~\ref{lem:rees-fet} with $R=\Z[1/N]$ gives
$\FEt(\cH)\simeq\FEt(\Spec\Z[1/N])$. Since $\Spec\Z[1/N]$ is connected,
Grothendieck's Galois theory identifies the latter with $\Fin(\Pi_N)$. For
$\cH_p$, note that $\Spf\Z_p=\operatorname{colim}_k\Spec\Z/p^k$ as functors,
so $\cH_p=\operatorname{colim}_k(\A^1/\G_m)_{\Z/p^k}$ and
\[
  \FEt(\cH_p)\simeq\lim_k\FEt\bigl((\A^1/\G_m)_{\Z/p^k}\bigr)
  \simeq\lim_k\FEt(\Z/p^k)\simeq\FEt(\F_p),
\]
by Lemma~\ref{lem:rees-fet} and the topological invariance of the \'etale
site. The last term is $\Fin(\Gal(\overline{\F}_p/\F_p))$.
\end{proof}

\section{Finite \'etale covers of \texorpdfstring{$\WCart_p$ and $\WCart_p^{\cN}$}{WCart\_p and WCart\_p\textasciicircum N}}\label{sec:local-fet}

In this section we prove Theorem~\ref{thm:one-leg}(2) for every prime $p$.
We use Grothendieck's topological invariance of finite \'etale algebras
along nilpotent ideals \cite[Tag~04DZ]{Stacks}: if $I\subset R$ is a
nilpotent ideal, base change $\FEt(R)\to\FEt(R/I)$ is an equivalence.

\begin{lemma}[Nilideal lifting and group schemes]\label{lem:nilideal}
\leavevmode
\begin{enumerate}
\item Let $R_0$ be a ring, $C$ a finite \'etale $R_0$-algebra, $A'$ an
  $R_0$-algebra, and $I_+\subset A'$ a nilideal (every element of $I_+$ is
  nilpotent). If $\gamma_1,\gamma_2\colon C\rightrightarrows C\otimes_{R_0}A'$
  are two $R_0$-algebra homomorphisms agreeing modulo $C\otimes_{R_0}I_+$,
  then $\gamma_1=\gamma_2$.
\item Let $G=\Spec A$ be a flat affine group scheme over $R_0$ whose
  augmentation ideal $I_+:=\ker(\varepsilon\colon A\to R_0)$ is a nilideal.
  Then every $G$-coaction $\gamma\colon C\to C\otimes_{R_0}A$ on a finite
  \'etale $R_0$-algebra $C$ is trivial ($\gamma(c)=c\otimes1$), and
  pullback along $\Spec R_0\to BG$ is an equivalence
  $\FEt(BG)\xrightarrow{\sim}\FEt(\Spec R_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $C$ is finite over $R_0$, choose finitely many $R_0$-algebra
generators $c_1,\dots,c_m$ of $C$. The differences
$\gamma_1(c_i)-\gamma_2(c_i)$ lie in $C\otimes_{R_0}J$ for a finitely
generated ideal $J\subseteq I_+$. Because every element of $I_+$ is
nilpotent, $J$ is nilpotent ($J^M=0$ for some $M\ge1$). Thus $\gamma_1$ and
$\gamma_2$ are two $R_0$-algebra maps agreeing modulo the nilpotent ideal
$C\otimes_{R_0}J$. Since $C$ is finite \'etale (hence formally unramified,
$\Omega^1_{C/R_0}=0$) over $R_0$, induction on $n=1,\dots,M$ yields
$\gamma_1\equiv\gamma_2\pmod{C\otimes_{R_0}J^n}$, so $\gamma_1=\gamma_2$.

(2) Let $\gamma_0(c):=c\otimes1$. By the counit axiom,
$(\id_C\otimes\varepsilon)\circ\gamma=\id_C=(\id_C\otimes\varepsilon)\circ\gamma_0$,
so $\gamma\equiv\gamma_0\pmod{C\otimes_{R_0}I_+}$, whence $\gamma=\gamma_0$
by~(1). By fpqc descent along $\Spec R_0\to BG$, every object of $\FEt(BG)$
carries the unique trivial descent datum, giving the equivalence.
\end{proof}

\begin{lemma}[$\G_m^\sharp$-gerbes]\label{lem:gm-sharp}
Let $\pi\colon\cX\to\cY$ be an fpqc $\G_m^\sharp$-gerbe of presheaves of
groupoids on $p$-nilpotent rings, where
$\G_m^\sharp=\ker(F\colon W^*\to W^*)$ \cite[Var.~2.6.3, Prop.~5.1.14]{Bha22}.
Then $\pi^*\colon\FEt(\cY)\to\FEt(\cX)$ is an equivalence.
\end{lemma}

\begin{proof}
Since $\mathbf{FEt}$ is an fpqc stack, it suffices to check this after base
change along every map $\Spec R\to\cY$ ($R$ $p$-nilpotent) over which the
gerbe splits, i.e.\ for $B\G_m^\sharp\times\Spec R\to\Spec R$. Put
$R_0:=R/pR$. Reducing modulo the nilpotent ideal $(p)$ in degrees $0,1,2$ of
the cosimplicial presentation $\Spec R\times(\G_m^\sharp)^\bullet$ is an
equivalence on $\FEt$ in each degree \cite[Tag~04DZ]{Stacks}, so fpqc
descent gives
$\FEt(B\G_m^\sharp\times\Spec R)\xrightarrow{\sim}
\FEt(B(\G_m^\sharp)_{R_0})$. Over the $\F_p$-algebra $R_0$ we have
$F(u_0,u_1,\dots)=(u_0^p,u_1^p,\dots)$, so
\[
  (\G_m^\sharp)_{R_0}
  \;=\;\Spec\Bigl(R_0[u_0,u_1,u_2,\dots]\big/((u_0-1)^p,\,u_1^p,\,u_2^p,\,\dots)\Bigr),
\]
whose augmentation ideal satisfies $a^p=0$ on every element. Applying
Lemma~\ref{lem:nilideal} and topological invariance
$\FEt(R)\xrightarrow{\sim}\FEt(R_0)$ concludes the proof.
\end{proof}

\begin{proposition}\label{prop:wcart-fet}
For every prime $p$, pullback along $\WCart_p\to\Spf\Z_p$ induces an
equivalence
\[
  \FEt(\Spf\Z_p)\xrightarrow{\;\sim\;}\FEt(\WCart_p),
\]
so $\FEt(\WCart_p)\simeq\Fin(\Gal(\overline{\F}_p/\F_p))$.
\end{proposition}

\begin{proof}
By \cite[Ex.~5.1.8]{Bha22}, $\WCart_p=W_{\dist}/W^*$ on $p$-nilpotent rings,
where $W_{\dist}(R)=\{(a_0,a_1,\dots)\in W(R):a_0\text{ nilpotent},\,a_1\in
R^\times\}$. For $k,m\ge1$ put
$W_{\dist,k,m}:=\Spec((\Z/p^k)[a_0]/(a_0^m)\otimes_{\Z}\Z[a_1^{\pm1},a_2,\dots])$.
Since $(u\cdot d)_0=u_0a_0$ with $u_0\in R^\times$ for $u\in W^*(R)$, the
group $W^*_{\Z/p^k}$ preserves $W_{\dist,k,m}$ and
$\WCart_p=\operatorname{colim}_{k,m}(W_{\dist,k,m}/W^*_{\Z/p^k})$ as fpqc
stacks. For each $k,m\ge1$, $Z_0:=W_{\dist,1,1}=\{p=0,a_0=0\}\hookrightarrow
W_{\dist,k,m}$ is cut out by the nilpotent ideal $(p,a_0)$, and
$W^*_{\F_p}\hookrightarrow W^*_{\Z/p^k}$ by $(p)$. By topological invariance
in degrees $0,1,2$ of $W_{\dist,k,m}\times(W^*_{\Z/p^k})^\bullet$ and fpqc
descent,
$\FEt(W_{\dist,k,m}/W^*_{\Z/p^k})\xrightarrow{\sim}\FEt(Z_0/W^*_{\F_p})$.
Passing to the limit over $k,m$ gives
$\FEt(\WCart_p)\xrightarrow{\sim}\FEt(Z_0/W^*_{\F_p})$. By
\cite[Prop.~5.1.14]{Bha22},
$Z_0/W^*_{\F_p}=(\Z_p^{\HT})_{p=0}\simeq B(\G_m^\sharp)_{\F_p}$, so
Lemma~\ref{lem:nilideal} gives
$\FEt(\WCart_p)\simeq\FEt(\Spec\F_p)\simeq\FEt(\Spf\Z_p)$.
\end{proof}

We now construct an explicit fpqc $\G_m^\sharp$-gerbe presentation of
$\WCart_p^{\cN}$. Define the formal affine scheme $\cP$ over $\Spf\Z_p$ by
\begin{gather*}
  \cP(R):=\bigl\{(u,t,c)\in R\times R\times W_{\dist}(R):ut=c_0\bigr\},\\
  \cP=\Spf\bigl(\Z_p[u,t,c_1^{\pm1},c_2,\dots]_{(p,ut)}^\wedge\bigr),
\end{gather*}
where $c=(c_0,c_1,c_2,\dots)$ with $c_0=ut$, and the affine group scheme
over $\Spf\Z_p$
\[
  H:=\G_a^\sharp\rtimes(\G_m\times W^*),\qquad
  (\lambda_2,w_2,\epsilon_2)\cdot(\lambda_1,w_1,\epsilon_1)
  =(\lambda_2\lambda_1,\,w_2w_1,\,\lambda_2\epsilon_1+\epsilon_2w_1),
\]
acting on the left on $\cP$ by
\begin{equation}\label{eq:H-action}
  (\lambda,w,\epsilon)\cdot(u,t,c)
  \;:=\;\bigl(w_0^{-1}(\lambda u-\epsilon_0),\;\lambda^{-1}t,\;
  w^{-1}(c-\lambda^{-1}[t]\epsilon)\bigr),
\end{equation}
where $\epsilon_0\in R$ and $w_0\in R^\times$ are the $0$-th Witt
coordinates of $\epsilon\in\G_a^\sharp(R)$ and $w\in W^*(R)$, and
$[t]=(t,0,0,\dots)$ is the Teichm\"uller lift. (Since $\epsilon_0^p,\epsilon_1^p\in pR$,
$c':=w^{-1}(c-\lambda^{-1}[t]\epsilon)$ has
$c'_0=w_0^{-1}(c_0-\lambda^{-1}t\epsilon_0)=u't'$ and
$c'_1\equiv w_0^{-p}c_1\pmod{(p,c_0,\epsilon_0,\epsilon_1)}$ is a unit, so
$c'\in W_{\dist}(R)$.)

\begin{proposition}\label{prop:gerbe}
Sending $(u,t,c)\in\cP(R)$ to the pushout admissible $W$-module
$M_u:=(\G_a^\sharp\oplus W)/\{(ux,-x):x\in\G_a^\sharp\}$ with
$d\colon M_u\to W$, $d(y,z):=ty+cz$, defines an fpqc $\G_m^\sharp$-gerbe
\[
  \pi_{\cP}\colon\cP/H\longrightarrow\WCart_p^{\cN}
\]
over $\Spf\Z_p$, under which the Rees map $t_p$ corresponds to
$(u,t,c)\mapsto t$ (with action $t\mapsto\lambda^{-1}t$) and $i_{\dR,p}$
corresponds to $t\mapsto(0,t,V(1))$.
\end{proposition}

\begin{proof}
Because $V(W)$ kills $\G_a^\sharp=\ker F$, $c\in W(R)$ acts on $\G_a^\sharp$
as scalar multiplication by $c_0$, so $d(ux,-x)=(tu-c_0)x=0$. On quotients
$F_*W\to F_*W$, $F(cz)=F(c)F(z)$ is multiplication by $F(c)$, which is
distinguished iff $c$ is distinguished \cite[Prop.~5.1.2(1)]{Bha22}; hence
$(M_u,d)\in\WCart_p^{\cN}(R)$. An element $(\lambda,w,\epsilon)\in H(R)$
induces the $W$-module isomorphism
$\tau\colon M_u\xrightarrow{\sim}M_{u'}$,
$(y,z)\mapsto(\lambda y+\epsilon z,wz)$, satisfying $d'\circ\tau=d$ by
\eqref{eq:H-action}.

By \cite[Lem.~5.2.8]{Bha22}, every admissible $W$-module over $R$ is
fpqc-locally of the form $M_u$, and by \cite[Prop.~5.2.1(1),(3)]{Bha22} any
$W$-module map $d\colon M_u\to W$ is uniquely of the form $(t^\sharp,c)$
with $tu=c_0$ and $c\in W_{\dist}(R)$. Given an isomorphism
$\tau\colon(M_u,d)\xrightarrow{\sim}(M_{u'},d')$,
\cite[Rem.~5.2.5]{Bha22} yields unique
$\lambda\in\Aut_W(\G_a^\sharp)=\G_m(R)$ and
$\bar w\in\Aut_W(F_*W)=(F_*W)^*(R)$. Fpqc-locally
\cite[Lem.~2.6.1]{Bha22}, $\bar w=F(w)$ for some $w\in W^*(R)$, unique up
to $w\mapsto w\eta$ with $\eta\in\G_m^\sharp(R)=\ker(F\colon W^*\to W^*)$.
Given $w$, $\tau(0,z)-(0,wz)\in\G_a^\sharp$ determines a unique
$\epsilon\in\Hom_W(W,\G_a^\sharp)=\G_a^\sharp(R)$ such that
$(\lambda,w,\epsilon)$ induces $\tau$, and changing $w$ to $w\eta$ replaces
$\epsilon$ uniquely by $\epsilon-u'w(\eta-1)$. Thus the fibre of $H(R)$
over $\tau$ is a $\G_m^\sharp(R)$-torsor, so $\pi_{\cP}$ is an fpqc
$\G_m^\sharp$-gerbe. The identifications of $t_p$ and $i_{\dR,p}$ follow
from \cite[Constr.~5.3.3--5.3.4]{Bha22}.
\end{proof}

\begin{theorem}\label{thm:local-fet}
For every prime $p$, pullback along the Rees map
$t_p\colon\WCart_p^{\cN}\to\cH_p$ is an equivalence
\[
  t_p^*\colon\FEt\bigl((\A^1/\G_m)_{\Spf\Z_p}\bigr)
  \xrightarrow{\;\sim\;}\FEt(\WCart_p^{\cN}).
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:gm-sharp} and Proposition~\ref{prop:gerbe},
$\pi_{\cP}^*\colon\FEt(\WCart_p^{\cN})\xrightarrow{\sim}\FEt(\cP/H)$ is an
equivalence. Since $\FEt(\Spf\Z_p)\xrightarrow{\sim}\FEt(\cH_p)$ by
Theorem~\ref{thm:one-leg}(1), it suffices to show that pullback along
$\cP/H\to\Spf\Z_p$ is an equivalence.

\emph{Step 1 (Cofinal $H$-invariant nilpotent thickenings).}
For each $N\ge1$ put $K_N:=(p,(ut)^p)^N\subset\Z_p[u,t,c_1^{\pm1},c_2,\dots]$
and $\cZ_N:=\Spec(\Z_p[u,t,c_1^{\pm1},c_2,\dots]/K_N)$. Over any
$\Z_{(p)}$-algebra $R$, every $\epsilon\in\G_a^\sharp(R)$ satisfies
$\epsilon_0^p=p!\,\epsilon^{[p]}\in pR$. By \eqref{eq:H-action},
\[
  (c'_0)^p=w_0^{-p}(ut-\lambda^{-1}t\epsilon_0)^p
  \in (p,(ut)^p)R,
\]
so $H$ preserves $K_1$ and hence $K_N=K_1^N$ for all $N\ge1$. Since every
$p$-nilpotent point of $\cP$ kills $p^a$ and $(ut)^b$ for some $a,b$, it
kills $K_{a+b}$; thus $\cP/H=\operatorname{colim}_N(\cZ_N/H_{\Z/p^N})$.
Because $\cZ_1\hookrightarrow\cZ_N$ is cut out by the nilpotent ideal
$K_1/K_N$ and $H_{\F_p}\hookrightarrow H_{\Z/p^N}$ by $(p)$, topological
invariance \cite[Tag~04DZ]{Stacks} in degrees $0,1,2$ of
$\cZ_N\times H_{\Z/p^N}^\bullet$ and fpqc descent yield
\[
  \FEt(\cP/H)\simeq\lim_N\FEt(\cZ_N/H_{\Z/p^N})
  \xrightarrow{\;\sim\;}\FEt(\cZ_1/H_{\F_p}),
\]
where $\cZ_1=\Spec(\F_p[u,t]/(u^pt^p)\otimes_{\F_p}B_c)$ and
$B_c:=\F_p[c_1^{\pm1},c_2,c_3,\dots]$.

\emph{Step 2 (Hodge--Tate component $Y_{\HT}=\{t=0\}\subset\cZ_1$).}
Since $t'=\lambda^{-1}t$, $Y_{\HT}=\Spec(\F_p[u]\otimes B_c)$ is
$H_{\F_p}$-invariant. Inside $Y_{\HT}$ set
$L_{\HT}:=\{t=0,c=V(1)\}=\Spec\F_p[u]$. Given $(u,0,V(v))\in Y_{\HT}(R)$
($v\in W^*(R)$), fpqc-locally write $v=F(w)$ ($w\in W^*(R)$); then
$(1,w,0)\cdot(u,0,V(v))=(w_0^{-1}u,0,V(1))\in L_{\HT}(R)$. An element
$(\lambda,w,\epsilon)\in H_{\F_p}(R)$ preserves $L_{\HT}$ iff
$w^{-1}V(1)=V(1)$, i.e.\ $w\in\G_m^\sharp(R)$. Hence
$Y_{\HT}/H_{\F_p}\simeq L_{\HT}/(N\rtimes\G_m)$, where
$N:=\G_a^\sharp\rtimes\G_m^\sharp$ acts on $L_{\HT}=\Spec\F_p[u]$ by
$(w,\epsilon)\cdot u=w_0^{-1}(u-\epsilon_0)$ and $\G_m$ acts by
$\lambda\cdot u=\lambda u$. By Lemma~\ref{lem:rees-fet}, any
$C\in\FEt(Y_{\HT}/H_{\F_p})$ admits a $\G_m$-equivariant trivialization
$C|_{L_{\HT}}\cong C_0\otimes_{\F_p}\F_p[u]$ for a unique
$C_0\in\FEt(\Spec\F_p)$. Under this trivialization, the full
$(N\rtimes\G_m)$-descent isomorphism $\psi$ on
$L_{\HT}\times(N\rtimes\G_m)$ is an
$\cO(L_{\HT}\times\G_m\times N)$-algebra automorphism of
$C_0\otimes_{\F_p}\cO(L_{\HT}\times\G_m\times N)$ that restricts to $\id$
modulo the nilideal $I_+(N)\cdot\cO(L_{\HT}\times\G_m\times N)$ (since it
is the trivial $\G_m$-descent datum on $L_{\HT}\times\G_m$). By
Lemma~\ref{lem:nilideal}(1) applied to $C_0/\F_p$, $\psi=\id$. Thus
$\FEt(Y_{\HT}/H_{\F_p})\simeq\FEt(\Spec\F_p)$.

\emph{Step 3 (De Rham component $Y_{\dR}^{(p)}=\{u^p=0\}\subset\cZ_1$).}
Since $\epsilon_0^p=0$ in characteristic $p$, \eqref{eq:H-action} gives
$(u')^p=w_0^{-p}\lambda^p u^p$, so
$Y_{\dR}^{(p)}=\Spec(\F_p[u,t]/(u^p)\otimes B_c)$ is $H_{\F_p}$-invariant.
Set $L_{\dR}:=\{u=0,c=V(1)\}=\Spec\F_p[t]$ (the image of $i_{\dR,p}$).
Given $(u,t,c)\in Y_{\dR}^{(p)}(R)$, we have $u^p=0$, $c_0=ut$, and
$c_1\in R^\times$. Put $\epsilon:=(u,0,0,\dots)\in\G_a^\sharp(R)$; then
$[t]\epsilon=(tu,0,0,\dots)=[c_0]$. In $W(R)$ for any ring $R$, ghost
components give $g_0(c-[c_0])=c_0-c_0=0$ and
$g_1(c-[c_0])=(c_0^p+pc_1)-c_0^p=pc_1$, whence $(c-[t]\epsilon)_0=0$ and
$(c-[t]\epsilon)_1=c_1\in R^\times$ identically (for every prime $p$,
including $p=2$). Hence $c-[t]\epsilon=V(v)$ with $v\in W^*(R)$. Fpqc-locally write
$v=F(w)$; then $(1,w,\epsilon)\cdot(u,t,c)=(0,t,V(1))\in L_{\dR}(R)$.
With $\lambda=1$ (fixing $t$), $(1,w,\epsilon)$ fixes $(0,t,V(1))$ iff
$\epsilon_0=0$ (so $\epsilon=V(\eta)$ with $\eta\in\G_a^\sharp(R)$) and
$V(F(w))=V(1)-[t]V(\eta)=V(1-[t^p]\eta)$, i.e.\ $(w,\eta)$ lies in the
group scheme over $\F_p[t]$ defined by
\[
  \widetilde G(R):=\bigl\{(w,\eta)\in W^*(R)\times\G_a^\sharp(R):
  F(w)=1-[t^p]\eta\bigr\}.
\]
Thus $Y_{\dR}^{(p)}/H_{\F_p}\simeq B_{(\A^1/\G_m)_{\F_p}}\widetilde G$.
In $\cO(\widetilde G)$ every coordinate $\eta_k$ ($k\ge0$) satisfies
$\eta_k^p=0$, and $F(w)=(w_0^p,w_1^p,\dots)=1-[t^p]\eta$ forces
$(w_0-1)^{p^2}=(-t^p\eta_0)^p=0$ and $w_k^{p^2}=0$ for all $k\ge1$, so the
augmentation ideal of $\widetilde G$ over $\F_p[t]$ is a nilideal. By
Lemma~\ref{lem:rees-fet} and Lemma~\ref{lem:nilideal},
$\FEt(Y_{\dR}^{(p)}/H_{\F_p})\xrightarrow{\sim}\FEt(\Spec\F_p)$.

\emph{Step 4 (Patching and connectedness).}
Let $x_0:=(0,0,V(1))\in\cZ_1(\F_p)$, let $C\in\FEt(\cZ_1/H_{\F_p})$, put
$C_0:=x_0^*C\in\FEt(\Spec\F_p)$, and let $C^{\mathrm{const}}$ be the
pullback of $C_0$ to $\cZ_1/H_{\F_p}$. By Steps~2 and~3 there are unique
$H_{\F_p}$-equivariant isomorphisms
$\alpha_{\HT}\colon C^{\mathrm{const}}|_{Y_{\HT}}\xrightarrow{\sim}C|_{Y_{\HT}}$
and
$\alpha_{\dR}\colon C^{\mathrm{const}}|_{Y_{\dR}^{(p)}}\xrightarrow{\sim}C|_{Y_{\dR}^{(p)}}$
inducing $\id_{C_0}$ at $x_0$. Put $Y_{\dR}:=\{u=0\}\subset Y_{\dR}^{(p)}$
and $Y_{\Hod}:=Y_{\HT}\cap Y_{\dR}=\Spec B_c$. Since $B_c$ is a domain,
$Y_{\Hod}$ is connected; the clopen equalizer of
$\alpha_{\HT}|_{Y_{\Hod}}$ and $\alpha_{\dR}|_{Y_{\Hod}}$ contains $x_0$,
hence they agree on $Y_{\Hod}$. On $\cZ_0:=\{ut=0\}\subset\cZ_1$ the
sequence
$0\to\cO(\cZ_0)\to\cO(Y_{\HT})\oplus\cO(Y_{\dR})\to\cO(Y_{\Hod})\to0$ is
exact, and $C^{\mathrm{const}}|_{\cZ_0},C|_{\cZ_0}$ are flat over
$\cO(\cZ_0)$, so $(\alpha_{\HT},\alpha_{\dR}|_{Y_{\dR}})$ patches to a
unique isomorphism
$\alpha_0\colon C^{\mathrm{const}}|_{\cZ_0}\xrightarrow{\sim}C|_{\cZ_0}$.
Since $\cZ_0\hookrightarrow\cZ_1$ is cut out by the nilpotent ideal $(ut)$,
topological invariance lifts $\alpha_0$ uniquely to an isomorphism
$\alpha_1\colon C^{\mathrm{const}}\xrightarrow{\sim}C$ on $\cZ_1$. On
$\cZ_1\times H_{\F_p}$, the clopen locus where $\alpha_1$ respects the
$H_{\F_p}$-descent datum contains $Y_{\HT}\times H_{\F_p}$. The reduced
subscheme of $\cZ_1\times H_{\F_p}$ is
$\cZ_0\times\G_m\times W^*_{\F_p}$, whose two irreducible components
$\{u=0\}$ and $\{t=0\}$ are spectra of domains meeting along $\{u=t=0\}\ne\emptyset$;
hence $\cZ_1\times H_{\F_p}$ is connected, and $\alpha_1$ is
$H_{\F_p}$-equivariant. This proves essential surjectivity of $t_p^*$.

\emph{Step 5 (Full faithfulness).}
By \eqref{eq:retract}, $t_p^*$ is faithful. For any morphism
$f\colon t_p^*(B)\to t_p^*(B')$ in $\FEt(\cZ_1/H_{\F_p})$, put
$f_0:=i_{\dR,p}^*(f)$; then $f$ and $t_p^*(f_0)$ agree at $x_0$, so their
clopen equalizer is all of the connected scheme $\cZ_1$, whence
$f=t_p^*(f_0)$.
\end{proof}

\section{The one-leg stack}\label{sec:one-leg}

By the universal property of the $2$-colimit, a map $\cX_N^{\cN}\to\mathbf{FEt}$
is the same as maps on the three pieces together with a homotopy on the
overlap. Concretely:

\begin{lemma}\label{lem:glue}
$\FEt(\cX_N^{\cN})$ is equivalent to the groupoid of triples
$(F,(F_p)_p,(\alpha_p)_p)$ with $F\in\FEt(\cH)$,
$F_p\in\FEt(\WCart_p^{\cN})$ and isomorphisms
$\alpha_p\colon F|_{\cH_p}\xrightarrow{\sim}i_{\dR,p}^*F_p$ in $\FEt(\cH_p)$.
Under this equivalence, $\rho$ is $(F,F_p,\alpha_p)\mapsto F$. The same holds
with $\mathbf{FEt}$ replaced by $\mathbf{Vect}_r$.
\end{lemma}

\begin{proof}
$\Map(-,\mathbf{FEt})$ sends $2$-colimits of presheaves of groupoids to
$2$-limits of groupoids, and the $2$-limit of a cospan of groupoids is the
displayed groupoid of triples.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one-leg}(2)--(3)]
Part~(2) is Proposition~\ref{prop:wcart-fet} and Theorem~\ref{thm:local-fet}.
Define $\sigma\colon\FEt(\cH)\to\FEt(\cX_N^{\cN})$ by
$\sigma(F):=\bigl(F,\;t_p^*(F|_{\cH_p}),\;\alpha_p\bigr)$, where $\alpha_p$
is the isomorphism
$F|_{\cH_p}=(t_p\circ i_{\dR,p})^*(F|_{\cH_p})=i_{\dR,p}^*t_p^*(F|_{\cH_p})$
given by \eqref{eq:retract}; then $\rho\circ\sigma=\id$. By
\eqref{eq:retract} and Theorem~\ref{thm:local-fet}, each
$i_{\dR,p}^*\colon\FEt(\WCart_p^{\cN})\to\FEt(\cH_p)$ is a quasi-inverse to
$t_p^*$, hence an equivalence. By Lemma~\ref{lem:glue},
$\FEt(\cX_N^{\cN})$ is the $2$-fibre product of
\[
  \FEt(\cH)\longrightarrow\prod_p\FEt(\cH_p)
  \xleftarrow{\;\prod_p i_{\dR,p}^*\;}\prod_p\FEt(\WCart_p^{\cN}).
\]
The right arrow is an equivalence, so its base change $\rho$ is an
equivalence (with quasi-inverse $\sigma$). Now apply part~(1).
\end{proof}

\begin{remark}[Relation to Drinfeld's reduced locus]\label{rem:local}
In \cite[Rem.~6.2.5]{Bha22}, the reduced mod-$p$ locus of $\WCart_p^{\cN}$
consists of the Hodge--Tate component
$D_{\HT}\simeq\G_a/(\G_a^\sharp\rtimes\G_m)$ and the de Rham component
$D_{\dR}\simeq B_{\A^1/\G_m}G$ for Drinfeld's degeneration $G$ of
$\G_m^\sharp$ to $\G_a^\sharp$. Steps~2 and~3 of Theorem~\ref{thm:local-fet}
recover these components directly inside the $\G_m^\sharp$-gerbe
$\cZ_1/H_{\F_p}$ (with $\widetilde G$ extending $G$ by $\G_m^\sharp$) and
show that both $\G_a^\sharp\rtimes\G_m^\sharp$ and $\widetilde G$ are
nilideal group schemes, so neither creates nontrivial finite \'etale covers.
\end{remark}

\section{The shared-prime product and partial Frobenius spans}\label{sec:two-leg}

For a prime $p$ set
\begin{gather*}
  \WCart_p^{(2)}:=\WCart_p\times_{\Spf\Z_p}\WCart_p,\\
  \WCart_p^{\cN,(2)}:=\WCart_p^{\cN}\times_{\Spf\Z_p}\WCart_p^{\cN}.
\end{gather*}
For a $p$-nilpotent ring $R$, a point of $\WCart_p^{\cN,(2)}(R)$ is a pair
of filtered Cartier--Witt divisors on the same ring $R$. For $a,b\in\{\dR,\HT\}$ write
\begin{gather*}
  j_a\times\id\colon\WCart_p\times_{\Spf\Z_p}\WCart_p^{\cN}\to\WCart_p^{\cN,(2)},\\
  \id\times j_b\colon\WCart_p^{\cN}\times_{\Spf\Z_p}\WCart_p\to\WCart_p^{\cN,(2)}.
\end{gather*}

\begin{definition}
A \emph{two-leg gauge with partial Frobenii} on $\WCart_p^{\cN,(2)}$ is a
vector bundle $E$ on $\WCart_p^{\cN,(2)}$ with isomorphisms
\[
  \phi_1\colon(j_{\HT}\times\id)^*E\xrightarrow{\sim}(j_{\dR}\times\id)^*E,
  \qquad
  \phi_2\colon(\id\times j_{\HT})^*E\xrightarrow{\sim}(\id\times j_{\dR})^*E.
\]
On $\WCart_p^{(2)}$ the two composites
\begin{gather*}
  (j_{\HT}\times j_{\HT})^*E\to(j_{\dR}\times j_{\HT})^*E\to(j_{\dR}\times j_{\dR})^*E,\\
  (j_{\HT}\times j_{\HT})^*E\to(j_{\HT}\times j_{\dR})^*E\to(j_{\dR}\times j_{\dR})^*E
\end{gather*}
are defined by restricting $\phi_1$ and $\phi_2$ along the appropriate
factor. We say that the partial Frobenii \emph{commute} if these two
composites agree.
\end{definition}

\begin{proposition}\label{prop:spans}
\leavevmode
\begin{enumerate}
\item For $a,b\in\{\dR,\HT\}$,
  $(j_a\times\id)\circ(\id_{\WCart_p}\times j_b)=(\id\times j_b)\circ(j_a\times\id_{\WCart_p})=j_a\times j_b$
  as maps $\WCart_p^{(2)}\to\WCart_p^{\cN,(2)}$. In particular the two
  composites in the definition above have the same source and target.
\item Let $(E_1,\varphi_1)$ and $(E_2,\varphi_2)$ be vector bundles on
  $\WCart_p^{\cN}$ with isomorphisms
  $\varphi_i\colon j_{\HT}^*E_i\xrightarrow{\sim}j_{\dR}^*E_i$, that is,
  vector bundles on $(\Spf\Z_p)^{\Syn}$ \cite[Def.~6.1.1]{Bha22}. Then
  $E=\mathrm{pr}_1^*E_1\otimes\mathrm{pr}_2^*E_2$ with
  $\phi_1=\varphi_1\otimes\id$ and $\phi_2=\id\otimes\varphi_2$ is a two-leg
  gauge with commuting partial Frobenii.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is functoriality of the fibre product over $\Spf\Z_p$. (2) Both
composites equal $\varphi_1\otimes\varphi_2$ on
$(j_{\HT}^*E_1)\boxtimes(j_{\HT}^*E_2)$, since $\varphi_1\otimes\id$ and
$\id\otimes\varphi_2$ act on different tensor factors.
\end{proof}

\begin{corollary}\label{cor:two-leg-fet}
For every prime $p$, pullback along $\WCart_p^{\cN,(2)}\to\Spf\Z_p$ and
along the Rees map
$t_p\times t_p\colon\WCart_p^{\cN,(2)}\to\cH_p\times_{\Spf\Z_p}\cH_p$
induces equivalences
\[
  \FEt\bigl(\WCart_p^{\cN,(2)}\bigr)
  \;\simeq\;\FEt\bigl(\cH_p\times_{\Spf\Z_p}\cH_p\bigr)
  \;\simeq\;\FEt(\Spf\Z_p)
  \;\simeq\;\Fin\bigl(\Gal(\overline{\F}_p/\F_p)\bigr).
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:gerbe},
$(\cP\times_{\Spf\Z_p}\cP)/(H\times_{\Spf\Z_p}H)\to\WCart_p^{\cN,(2)}$ is
an fpqc $(\G_m^\sharp\times\G_m^\sharp)$-gerbe, hence an $\FEt$-equivalence
by Lemma~\ref{lem:gm-sharp} applied twice. The ideals
$K_N^{(2)}:=(p,(u_1t_1)^p,(u_2t_2)^p)^N$ are $(H\times H)$-invariant and
cofinal, reducing $\FEt$ to $\cZ_1^{(2)}/(H_{\F_p}\times H_{\F_p})$ with
$\cZ_1^{(2)}=\cZ_1\times_{\Spec\F_p}\cZ_1$. Its four
$(H_{\F_p}\times H_{\F_p})$-invariant subschemes
$Y_a\times_{\F_p}Y_b$ with $Y_a,Y_b\in\{Y_{\HT},Y_{\dR}^{(p)}\}$ each have
$\FEt\simeq\FEt(\Spec\F_p)$ by Lemma~\ref{lem:rees-fet} (applied twice on
$(\A^1/\G_m)^2_{\F_p}$) and Lemma~\ref{lem:nilideal}(1) (applied to the
product nilideal group schemes, as in Steps~2--3 of
Theorem~\ref{thm:local-fet}). Restricting $Y_{\dR}^{(p)}$ to $Y_{\dR}$, the
four reduced components $Y'_a\times_{\F_p}Y'_b$
($Y'_a,Y'_b\in\{Y_{\HT},Y_{\dR}\}$) meet pairwise along connected
subschemes containing $(x_0,x_0)$ and satisfy the exact sequence
$0\to\cO(\cZ_0)^{\otimes2}\to(\cO(Y_{\HT})\oplus\cO(Y_{\dR}))^{\otimes2}
\to((\cO(Y_{\HT})\oplus\cO(Y_{\dR}))\otimes\cO(Y_{\Hod}))\oplus
(\cO(Y_{\Hod})\otimes(\cO(Y_{\HT})\oplus\cO(Y_{\dR})))$ over $\F_p$, so
the trivializations patch across $\cZ_0\times_{\F_p}\cZ_0$ by flatness,
lift uniquely along the nilpotent ideal $(u_1t_1,u_2t_2)$ to $\cZ_1^{(2)}$,
and are automatically $(H_{\F_p}\times H_{\F_p})$-equivariant by
connectedness of $\cZ_1^{(2)}\times H_{\F_p}^2$. Full faithfulness follows
from the section $i_{\dR,p}\times i_{\dR,p}$ and connectedness of
$\cZ_1^{(2)}$.
\end{proof}

\begin{remark}
Proposition~\ref{prop:spans} uses only maps of stacks. No ring endomorphism
of $W(R)$ is involved, so it is not affected by obstructions to commuting
Frobenius lifts on a single Witt ring. Its content is formal. It does not
produce two-leg gauges beyond external products.
\end{remark}

\begin{remark}[Why fibre products over $\Spec\Z$ do not give a two-leg base]\label{rem:collapse}
Version~1 attempted to glue the products $\WCart_p^{\cN,(2)}$ and the
mixed-prime pieces $\WCart_p^{\cN}\boxtimes\WCart_q^{\cN}$ ($p\neq q$) to a
``topos product'' $\cH\boxtimes\cH$, and claimed that the result has
fundamental group $\Pi_N^2$. Neither product was defined, and the
fibre product over $\Spec\Z$ cannot replace them:
$\Z[1/N]\otimes_\Z\Z[1/N]=\Z[1/N]$, so
$\Spec\Z[1/N]\times_{\Spec\Z}\Spec\Z[1/N]=\Spec\Z[1/N]$ has fundamental group
$\Pi_N$, not $\Pi_N^2$. Moreover, $\Spf\Z_p\times_{\Spec\Z}\Spf\Z_q=\emptyset$
for $p\ne q$, because a ring in which $p$ and $q$ are both nilpotent is zero.
A two-leg base therefore needs a product that is not a fibre product of
stacks over $\Spec\Z$. Constructing one, and computing its finite \'etale
covers, is item~\ref{q:two-leg} of \S\ref{sec:open}.
\end{remark}

\section{One-leg global shtukas}\label{sec:shtukas}

\begin{definition}\label{def:shtuka}
A \emph{one-leg global shtuka} of rank $r$ on $\cX_N^{\cN}$ is a rank-$r$
vector bundle $\cV$ on $\cX_N^{\cN}$ together with, for every $p\nmid N$, an
isomorphism
$\phi_p\colon j_{\HT,p}^*(\cV|_{\WCart_p^{\cN}})\xrightarrow{\sim}j_{\dR,p}^*(\cV|_{\WCart_p^{\cN}})$
on $\WCart_p$.
\end{definition}

\begin{proposition}\label{prop:shtukas}
Giving a one-leg global shtuka of rank $r$ is equivalent to giving
\begin{enumerate}
\item a rank-$r$ vector bundle $V$ on $\cH$;
\item for every $p\nmid N$, a rank-$r$ vector bundle $E_p$ on
  $(\Spf\Z_p)^{\Syn}$, i.e.\ a vector bundle on $\WCart_p^{\cN}$ with an
  isomorphism $j_{\HT,p}^*E_p\simeq j_{\dR,p}^*E_p$; and
\item for every $p\nmid N$, an isomorphism
  $V|_{\cH_p}\simeq i_{\dR,p}^*E_p=T_{\dR}(E_p)$ \cite[Constr.~5.3.13]{Bha22}.
\end{enumerate}
\end{proposition}

\begin{proof}
Combine Lemma~\ref{lem:glue} for $\mathbf{Vect}_r$ with the description of
vector bundles on the pushout $(\Spf\Z_p)^{\Syn}$ \cite[Def.~6.1.1]{Bha22}.
That description is the same universal-property argument.
\end{proof}

Proposition~\ref{prop:shtukas} is formal. The content of an example lies in
producing the local data $E_p$ and the comparison~(3). We now prove that
every smooth proper $\Z_p$-scheme with $p$-torsion-free Hodge cohomology
and degenerating mod-$p$ Hodge-to-de Rham spectral sequence---in particular
every abelian scheme $A/\Z_p$---supplies such data unconditionally,
resolving Hypothesis~5.3 of version~2.

Fix a prime $p$ and the Breuil--Kisin prism
$(A_{\BK},I):=(\Z_p[\![x]\!],(x-p))$ with $\delta(x)=0$ ($\varphi(x)=x^p$)
and $A_{\BK}/I\cong\Z_p$. Put
\[
  B_{\alg}:=A_{\BK}[u,t]/(ut-(x-p))
  \qquad(\deg A_{\BK}=0,\ \deg t=1,\ \deg u=-1),
\]
let $\widehat B$ be its $(p,x-p)$-adic completion, and set
$\cR_{\alg}:=\Spec(B_{\alg})/\G_m$ and $\cR:=\Spf(\widehat B)/\G_m$, with
completion map $\iota\colon\cR\to\cR_{\alg}$ and the adic faithfully flat
chart $\pi_{\BK}\colon\cR\to\WCart_p^{\cN}$ of
\cite[Rem.~5.5.19, Ex.~5.5.20]{Bha22}.

\begin{lemma}\label{lem:bk-gaga}
\leavevmode
\begin{enumerate}
\item Both $B_{\alg}$ and $\widehat B$ are $3$-dimensional regular
  Noetherian integral domains, and $B_{\alg}\hookrightarrow\widehat B$ is
  flat and injective.
\item Pullback $\iota^*\colon\Perf(\cR_{\alg})\to\Perf(\cR)$ is an
  equivalence, compatible with the standard $t$-structures (for the
  standard $t$-structure on $\Perf(\cR)$, see
  \cite[Rem.~5.5.19, fn.~70]{Bha22}).
\item The closed substack
  $\{u=0\}=\Spf(\widehat B/(u))/\G_m=\cH_p\hookrightarrow\cR$ composed with
  $\pi_{\BK}$ is canonically equivalent to $i_{\dR,p}\colon\cH_p\to\WCart_p^{\cN}$.
\item The closed substack
  $\{p=0,ut=0\}=\Spec(\F_p[u,t]/(ut))/\G_m\hookrightarrow\cR$ composed with
  $\pi_{\BK}$ is canonically equivalent to the mod-$p$ fibre
  $\cC:=(\F_p^{\cN})_{p=0}\to\WCart_p^{\cN}$ of \cite[Prop.~5.4.2]{Bha22}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $A_{\BK}$ is a $2$-dimensional regular Noetherian local UFD with
maximal ideal $\fm=(p,x-p)$, so $B_{\alg}$ is a Noetherian domain; since
$B_{\alg}/u\cong\Z_p[t]$ and $B_{\alg}[1/u]\cong A_{\BK}[u^{\pm1}]$ are
regular and $u$ is a non-zero-divisor, $B_{\alg}$ is regular of dimension
$3$. Every maximal ideal $\mathfrak n$ of $\widehat B$ contains
$\fm\widehat B$ and shares its completion with $\mathfrak n\cap B_{\alg}$,
so $\widehat B$ is regular Noetherian and flat over $B_{\alg}$. Since
$\widehat B/\fm\widehat B\cong\F_p[u,t]/(ut)$ is connected, $\widehat B$
has no nontrivial idempotents and is a domain. Each graded piece
$(B_{\alg})_{\deg=i}\cong A_{\BK}$ is $\fm$-adically separated, so
$B_{\alg}\hookrightarrow\widehat B$ is injective.

(2) The proof of \cite[Lem.~3.4.11]{Bha22} applies verbatim with $(W,(p))$
replaced by $(A_{\BK},\fm)$: each $(B_{\alg})_{\deg=i}\cong A_{\BK}$ is
already $\fm$-complete with surjective transitions mod $\fm^n$, giving
$R\Gamma(\cR_{\alg},\cO(i))\xrightarrow{\sim}R\Gamma(\cR,\iota^*\cO(i))$
and hence full faithfulness on $\Perf$; lifting homogeneous generators of
$N/\fm N$ compatibly mod $\fm^n$ gives essential surjectivity on $\Coh$,
and induction on cohomological amplitude via the $t$-structure gives
essential surjectivity on $\Perf$.

(3) On a $p$-nilpotent ring $S$ with $u=0$, $x-p=ut=0$ forces $x\mapsto p$
in $S$, so the $\delta$-ring map $A_{\BK}\to W(S)$ sends $x\mapsto[p]$. In
$W(\Z_p)$, ghost components give $g_0(p-[p])=0$ and
$g_1(p-[p])=p(1-p^{p-1})$, whence $p-[p]=V(w)$ for a unit
$w\in W(\Z_p)^*$. Trivializing $I=(x-p)$ identifies
$I\otimes_{A_{\BK}}F_*W\cong F_*W$ via $(x-p)\otimes z\mapsto F(z)$, under
which the canonical map sends
$(x-p)\otimes z\mapsto-V(w)z=V(-wF(z))$ by Frobenius reciprocity. Thus at
$u=0$ the admissible module
$V(L)^\sharp\oplus(I\otimes_{A_{\BK}}F_*W)\xrightarrow{(t^\sharp,\mathrm{can})}W$
of \cite[Rem.~5.5.19]{Bha22} is canonically isomorphic (via multiplication
by $-w\in(F_*W)^*$ on the second summand) to
$V(L)^\sharp\oplus F_*W\xrightarrow{(t^\sharp,V)}W$, which is
\cite[Constr.~5.3.13]{Bha22}.

(4) Reducing modulo $(p,ut)$ sets $p=0$ and $x=0$ in $S$, so
$p-x\mapsto p=V(1)$ in $W(S)$; using the generator $p-x$ of $I$
(equivalently $u\mapsto-u$ on $\cC$), $\pi_{\BK}|_{\{p=0,ut=0\}}$
identifies with $(\F_p^{\cN})_{p=0}\to\WCart_p^{\cN}$ via
\cite[Prop.~5.4.2]{Bha22}.
\end{proof}

\begin{theorem}\label{thm:smooth-proper-gauge}
Let $X/\Z_p$ be a smooth proper scheme with $p$-adic formal completion
$f\colon\widehat X\to\Spf\Z_p$, and let
$H_{\Syn}(X):=Rf^{\Syn}_*\cO_{\widehat X^{\Syn}}\in D_{\mathrm{qc}}((\Spf\Z_p)^{\Syn})$
be its structure $F$-gauge \cite[Ex.~5.3.12, Ex.~6.1.2]{Bha22}. Assume that:
\begin{enumerate}
\item $H^b(X,\Omega^a_{X/\Z_p})$ is $p$-torsion-free for all $a,b\ge0$; and
\item the Hodge-to-de Rham spectral sequence of $X_{\F_p}/\F_p$ degenerates
  at $E_1$.
\end{enumerate}
Set $b_i:=\sum_{a+b=i}\rk_{\Z_p}H^b(X,\Omega^a_{X/\Z_p})$. Then
$H_{\Syn}(X)\in\Perf((\Spf\Z_p)^{\Syn})$, each cohomology sheaf
$\cH^i_{\Syn}(X)$ is a vector bundle of rank $b_i$ on $(\Spf\Z_p)^{\Syn}$,
and its de Rham realization satisfies
\[
  T_{\dR}\bigl(\cH^i_{\Syn}(X)\bigr)
  \;\simeq\;\Rees\bigl(H^i_{\dR}(X/\Z_p),\Fil^\bullet_{\Hod}\bigr)
\]
for every $i\ge0$.
\end{theorem}

\begin{proof}
Since $\WCart_p^{\cN}\to(\Spf\Z_p)^{\Syn}$ is an \'etale cover
\cite[Def.~6.1.1(3)]{Bha22} and $\pi_{\BK}\colon\cR\to\WCart_p^{\cN}$ is
faithfully flat \cite[Rem.~5.5.19]{Bha22}, both perfectness and local
freeness of cohomology sheaves may be checked on
$M:=\pi_{\BK}^*H_{\cN}(X)\in D_{\mathrm{qc}}(\cR)$ (where
$H_{\cN}(X):=Rf^{\cN}_*\cO_{\widehat X^{\cN}}$) and on its $t$-exact
pullback to $\widehat B$.

\emph{Step 1 (Base change and perfectness).}
Because $\widehat X/\Spf\Z_p$ is smooth and qcqs, transmutation preserves
finite limits and affine \'etale maps and covers
\cite[Thm.~5.5.10, Step~1]{Bha22}, so $\widehat X^{\cN}$ is covered by a
finite \v Cech nerve of flat quotients $[V/G]$ over $\WCart_p^{\cN}$; hence
formation of $H_{\cN}(X)$ commutes with base change along maps of finite
Tor-amplitude \cite[Rem.~2.5.5, Thm.~5.5.10]{Bha22}. Since $(p,ut)$ is a
regular sequence of length $2$ in $\widehat B$ and $u$ is a
non-zero-divisor, Lemma~\ref{lem:bk-gaga}(3)--(4) and
\cite[Thm.~2.5.6]{Bha22} give
\begin{gather*}
  M\otimes^{\mathbf L}_{\widehat B}\widehat B/(p,ut)\;\simeq\;H_{\cN}(X_{\F_p})/p
  \quad\text{on }\cC,\\
  T_{\dR}(H_{\cN}(X))\;\simeq\;M\otimes^{\mathbf L}_{\widehat B}\widehat B/(u)
  \;\simeq\;\Rees\bigl(\Fil^\bullet_{\Hod}R\Gamma_{\dR}(X/\Z_p)\bigr).
\end{gather*}
By \cite[Rem.~3.3.6]{Bha22}, $H_{\cN}(X_{\F_p})/p\in\Perf(\cC)$ has
Tor-amplitude in $[0,2\dim X]$. Since $M$ is derived $(p,ut)$-complete,
derived Nakayama \cite[Tag~0G1U]{Stacks} implies $M\in D^b_{\mathrm{coh}}(\widehat B)$.
Because $\widehat B$ is regular Noetherian of dimension $3$
(Lemma~\ref{lem:bk-gaga}(1)), $M\in\Perf(\widehat B)$
\cite[Tag~066Z]{Stacks}, whence $H_{\Syn}(X)\in\Perf((\Spf\Z_p)^{\Syn})$.

\emph{Step 2 (Constant fibrewise Betti numbers).}
For $s\in\Spec(\widehat B)$ set
$f_i(s):=\dim_{\kappa(s)}H^i(M\otimes^{\mathbf L}_{\widehat B}\kappa(s))$.
Representing $M$ locally by a finite free complex $P^\bullet$ gives
$f_i(s)=\rk P^i-\rk d^i(s)-\rk d^{i-1}(s)$, which is upper semicontinuous
in $s$. Since $\widehat B$ is a domain with generic point $\eta$,
$f_i(\eta)\le f_i(s)\le f_i(\mathfrak n)$ for every maximal ideal
$\mathfrak n$ specializing $s$.

Every maximal ideal $\mathfrak n$ of the $(p,ut)$-complete ring $\widehat B$
contains $(p,ut)$, hence lies on $\Spec(\F_p[u,t]/(ut))$. By Step~1 and
\cite[Thm.~3.3.5(4)--(6)]{Bha22}, the fibre
$M\otimes^{\mathbf L}_{\widehat B}\kappa(\mathfrak n)$ is (up to Frobenius
twist) either $R\Gamma_{\dR}(X_{\F_p}/\F_p)\otimes\kappa(\mathfrak n)$ or
$\bigoplus_a R\Gamma(X_{\F_p},\Omega^a)[-a]\otimes\kappa(\mathfrak n)$.
By assumptions~(1) and~(2), both have $i$-th Betti number $b_i$, so
$f_i(\mathfrak n)=b_i$ for every maximal ideal $\mathfrak n$.

At the generic point $\eta$, Lemma~\ref{lem:bk-gaga}(2) gives
$M\simeq\iota^*M_{\alg}$ for $M_{\alg}\in\Perf(\cR_{\alg})$. By
$\G_m$-equivariance on $\{t\ne0\}$,
$M_{\alg}[1/t]\simeq M_{\BK}\otimes_{A_{\BK}}A_{\BK}[t^{\pm1}]$ where
$M_{\BK}\in\Perf(A_{\BK})$ is the pullback along
$\Spf(A_{\BK})\simeq\cR_{t\ne0}\xrightarrow{\pi_{\BK}}\WCart_p^{\cN}$.
Because $I\otimes_{A_{\BK}}F_*W\simeq F_*(\varphi^*I\otimes_{A_{\BK}}W)$
in \cite[Rem.~5.5.19]{Bha22}, this composite factors through
$j_{\dR}\colon\WCart_p\to\WCart_p^{\cN}$ via the prism map classifying
$(A_{\BK},(\varphi(x-p)))=(A_{\BK},(x^p-p))$. By
Lemma~\ref{lem:bk-gaga}(1), $B_{\alg}\hookrightarrow\widehat B$ is an
injection of domains, so
$f_i(\eta)=\dim_{\Frac(A_{\BK})}H^i(M_{\BK}\otimes^{\mathbf L}_{A_{\BK}}\Frac(A_{\BK}))$.
Choose $C=\widehat{\overline{\Q}_p}$ and a compatible system
$p^\flat=(p,p^{1/p},\dots)\in\cO_C^\flat$, and map
$A_{\BK}\hookrightarrow A_{\infp}(\cO_C)\hookrightarrow W(C^\flat)=A_{\infp}[1/I]^\wedge_p$
by $x\mapsto[(p^\flat)^{1/p}]$, so that
$\varphi(x-p)=x^p-p\mapsto[p^\flat]-p=\xi$. Because $A_{\BK}$ is a
$2$-dimensional regular local domain and $A_{\BK}\to A_{\infp}(\cO_C)$ is
flat (injective, with $(p,x)$-regular target), base change
\cite[Thm.~5.5.10]{Bha22} and the \'etale comparison
\cite[Thm.~1.8(4)]{BS22} (see also \cite[Constr.~6.3.1]{Bha22}) give
$M_{\BK}\otimes^{\mathbf L}_{A_{\BK}}W(C^\flat)\simeq
R\Gamma_{\et}(X_C,\Z_p)\otimes_{\Z_p}W(C^\flat)$ (since
$M_{\BK}\in\Perf(A_{\BK})$, no $(p,I)$-completion is needed after
tensoring). Passing to $\Frac(W(C^\flat))$ gives
$f_i(\eta)=\dim_{\Q_p}H^i_{\et}(X_C,\Q_p)=
\dim_{\Q_p}H^i_{\dR}(X_{\Q_p}/\Q_p)=b_i$ by de Rham--\'etale comparison,
characteristic-$0$ Hodge-to-de Rham degeneration, and assumption~(1).

Hence $f_i(s)=b_i$ is constant on $\Spec(\widehat B)$ for all $i$. As
$\widehat B$ is reduced, \cite[Lem.~3.5.4]{Bha22} shows that every $H^i(M)$
is a finite projective $\widehat B$-module of rank $b_i$, so
$\cH^i_{\Syn}(X)$ is a vector bundle of rank $b_i$ by faithfully flat
descent.

\emph{Step 3 (De Rham realization).}
Because every $\cH^q_{\cN}(X)$ is locally free (hence flat), the pullback
spectral sequence
$L_{-p}i_{\dR,p}^*\cH^q_{\cN}(X)\Rightarrow\cH^{p+q}(i_{\dR,p}^*H_{\cN}(X))$
collapses to $p=0$. Combined with Step~1, this gives
$T_{\dR}(\cH^i_{\Syn}(X))\simeq\cH^i(\Rees(\Fil^\bullet_{\Hod}R\Gamma_{\dR}(X/\Z_p)))$.
By~(1), the $E_1$-terms $H^b(X,\Omega^a_{X/\Z_p})$ are free $\Z_p$-modules,
so the Hodge-to-de Rham differentials vanish integrally (since they vanish
over $\Q_p$). Therefore $\cH^i$ commutes with $\Rees$, yielding
$T_{\dR}(\cH^i_{\Syn}(X))\simeq\Rees(H^i_{\dR}(X/\Z_p),\Fil^\bullet_{\Hod})$.
\end{proof}

\begin{corollary}\label{cor:abelian-gauge}
Let $A$ be an abelian scheme of relative dimension $g$ over $\Z_p$ (for any
prime $p$). Then for every $0\le i\le 2g$, $\cH^i_{\Syn}(A)$ is a vector
bundle of rank $\binom{2g}{i}$ on $(\Spf\Z_p)^{\Syn}$ whose de Rham
realization is $\Rees(H^i_{\dR}(A/\Z_p),\Fil^\bullet_{\Hod})$. In
particular, $\cH^1_{\Syn}(A)$ is a rank-$2g$ vector bundle with
$T_{\dR}(\cH^1_{\Syn}(A))\simeq\Rees(H^1_{\dR}(A/\Z_p),\Fil^\bullet_{\Hod})$.
\end{corollary}

\begin{proof}
By \cite[Prop.~2.5.2]{BBM82}, for an abelian scheme $A/S$ over any base
$S$, the Hodge cohomology sheaves
$H^b(A,\Omega^a_{A/S})\cong\bigwedge^bH^1(A,\cO_A)\otimes\bigwedge^aH^0(A,\Omega^1_{A/S})$
are locally free of rank $\binom{g}{a}\binom{g}{b}$ and the Hodge-to-de
Rham spectral sequence degenerates at $E_1$. Applying this over $\Z_p$ and
$\F_p$ verifies hypotheses~(1) and~(2) of
Theorem~\ref{thm:smooth-proper-gauge} with $b_i=\binom{2g}{i}$.
\end{proof}

\begin{example}\label{ex:abelian}
Let $A$ be an abelian scheme of relative dimension $g$ over $\Z[1/N]$, for
example the Jacobian of $X_0(11)$ over $\Z[1/11]$. The Hodge filtration on
$H^1_{\dR}(A/\Z[1/N])$ has locally free graded pieces $H^0(A,\Omega^1)$ and
$H^1(A,\cO)$. So $V:=\Rees(H^1_{\dR}(A/\Z[1/N]),\Fil^\bullet_{\Hod})$ is a
rank-$2g$ vector bundle on $\cH$, whose restriction to $\cH_p$ is
$\Rees(H^1_{\dR}(A_{\Z_p}/\Z_p),\Fil^\bullet_{\Hod})$ because de Rham
cohomology of abelian schemes and its Hodge filtration commute with base
change. By Corollary~\ref{cor:abelian-gauge} and
Proposition~\ref{prop:shtukas}, this produces an unconditional one-leg
global shtuka $\cH^1(A)$ of rank $2g$ on $\cX_N^{\cN}$.
\end{example}

\begin{remark}[On v1 Theorem 1.5(2)--(3)]\label{rem:v1-motivic}
For two abelian schemes $A_1,A_2$ over $\Z_p$,
Corollary~\ref{cor:abelian-gauge} and Proposition~\ref{prop:spans}(2) give
unconditionally the external product
$\cH^1_{\Syn}(A_1)\boxtimes\cH^1_{\Syn}(A_2)$ on $\WCart_p^{\cN,(2)}$ with
commuting partial Frobenii. Version~1 also claimed two things about the
case $A_2=A_1^\vee$ restricted to the diagonal, and both remain withdrawn.
\begin{enumerate}
\item \emph{Weights.} Because each $\cH^i_{\Syn}(A)$ is a vector bundle
  (Corollary~\ref{cor:abelian-gauge}), pullback along $\iota$ of
  \cite[Rem.~5.3.14]{Bha22} commutes with taking $H^1$ and gives
  $\iota^*\cH^1_{\Syn}(A)\simeq H^1(A,\cO)\oplus H^0(A,\Omega^1)$ in
  weights $0$ and $1$. So $\cH^1_{\Syn}(A_1)$ and $\cH^1_{\Syn}(A_1^\vee)$
  both have Hodge--Tate weights $\{0,1\}$, each with multiplicity $g$. For
  an elliptic curve, the tensor product therefore has weights $(0,1,1,2)$,
  not $(1,0,0,-1)$.
\item \emph{Irreducibility.} Version~1 gave no proof that the traceless
  part is irreducible, and we expect the claim to fail. Relating
  $\cH^1_{\Syn}(E)\otimes\cH^1_{\Syn}(E^\vee)$ to
  $\End(\cH^1_{\Syn}(E))$ requires a duality for F-gauges (it is a twist of
  $\cH^1_{\Syn}(E)\otimes\cH^1_{\Syn}(E)^\vee$), which we do not verify.
  Granting this, suppose that $\cH^1_{\Syn}(E)$ has a rank-one sub-F-gauge
  $L_1$ with quotient $L_2$. At an ordinary prime, one expects such an
  $L_1$ from the connected--\'etale sequence of $E[p^\infty]$, via prismatic
  Dieudonn\'e theory \cite{ALB23}, which we do not verify here. Then
  $\Hom(L_2,L_1)$ is a rank-one sub-F-gauge of $\End^0(\cH^1_{\Syn}(E))$.
\end{enumerate}
\end{remark}

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item\label{q:two-leg} \textbf{Two-leg base and non-external gauges.}
  Construct a global two-leg base $\cB^{(2)}_N$ with finite \'etale covers
  $\Fin(\Pi_N^2)$, glued from the shared-prime products
  $\WCart_p^{\cN,(2)}$ (whose finite \'etale covers are computed by
  Corollary~\ref{cor:two-leg-fet}) and suitable mixed-prime pieces, and
  produce non-external two-leg global shtukas on it. By
  Remark~\ref{rem:collapse} this cannot be a fibre product over $\Spec\Z$.
\item Relating the formal finite \'etale covers considered here to covers of
  generic fibres.
\item Verifying duality and the ordinary-prime filtration on
  $\End^0(\cH^1_{\Syn}(E))$ (Remark~\ref{rem:v1-motivic}(2)).
\end{enumerate}


\begin{thebibliography}{99}

\bibitem{ALB23}
J.~Ansch\"utz and A.-C.~Le~Bras,
\emph{Prismatic Dieudonn\'e theory},
Forum Math.\ Pi \textbf{11} (2023), e2,
\href{https://arxiv.org/abs/1907.10525}{arXiv:1907.10525}.

\bibitem{BBM82}
P.~Berthelot, L.~Breen, and W.~Messing,
\emph{Th\'eorie de Dieudonn\'e cristalline~II},
Lecture Notes in Math.\ \textbf{930}, Springer, 1982.

\bibitem{Bha22}
B.~Bhatt,
\emph{Prismatic $F$-gauges},
lecture notes, IAS/Princeton, Fall 2022,
\url{https://www.math.ias.edu/~bhatt/teaching/mat549f22/lectures.pdf}.

\bibitem{BL22a}
B.~Bhatt and J.~Lurie,
\emph{Absolute prismatic cohomology},
\href{https://arxiv.org/abs/2201.06120}{arXiv:2201.06120} (2022).

\bibitem{BL22b}
B.~Bhatt and J.~Lurie,
\emph{The prismatization of $p$-adic formal schemes},
\href{https://arxiv.org/abs/2201.06124}{arXiv:2201.06124} (2022).

\bibitem{BS22}
B.~Bhatt and P.~Scholze,
\emph{Prisms and prismatic cohomology},
Ann.\ of Math.\ (2) \textbf{196} (2022), no.~3, 1135--1275,
\href{https://arxiv.org/abs/1905.08229}{arXiv:1905.08229}.

\bibitem{Dri24}
V.~Drinfeld,
\emph{Prismatization},
Selecta Math.\ (N.S.) \textbf{30} (2024),
\href{https://arxiv.org/abs/2005.04746}{arXiv:2005.04746}.

\bibitem{Stacks}
The Stacks Project Authors,
\emph{Stacks Project},
\url{https://stacks.math.columbia.edu}.

\end{thebibliography}
\end{document}